\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm,footskip=12mm]{geometry}
\usepackage{microtype,xcolor,titlesec,fancyhdr,booktabs}
\definecolor{linkblue}{HTML}{185B89}
\usepackage[colorlinks=true,linkcolor=linkblue,urlcolor=linkblue,citecolor=linkblue]{hyperref}
\definecolor{slate}{HTML}{414A53}
\hypersetup{pdftitle={On the limitations of adaptive tradeoff functions in marginal-constrained entropy accumulation},pdfauthor={Zhelin Tian}}
\titleformat{\section}{\normalfont\Large\sffamily\bfseries}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalfont\large\sffamily\bfseries}{\thesubsection}{.75em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .6ex minus .3ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .4ex}{.8ex}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\decl}[1]{\texttt{\detokenize{#1}}}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\newcommand{\Eout}{E_{\mathrm{out}}}
\newcommand{\rhdg}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\pstart}{\clearpage}
\hypersetup{pdfsubject={A local recovery criterion and sharp discrepancies for finite families of score functions},bookmarksnumbered=true}
\title{On the limitations of adaptive tradeoff functions in marginal-constrained entropy accumulation}
\author{Zhelin Tian}
\date{17 December 2026\quad$\cdot$\quad Revised 19 December 2026}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\sffamily\bfseries\fontsize{20}{24}\selectfont\raggedright\@title\par}
  \vspace{7pt}
  \noindent{\sffamily\large\@author\par}
  \vspace{2pt}
  \noindent{\sffamily\small\color{slate}Lund University, Sweden\quad$\cdot$\quad\@date\par}
  \vspace{6pt}
  \hrule height .45pt
  \vspace{10pt}}
\makeatother
\renewenvironment{abstract}
  {\leftskip=1.5em\rightskip=1.5em\noindent\small\textbf{Abstract.}\space\ignorespaces}
  {\par}
\begin{document}
\maketitle
\begin{abstract}
Arqand and Tan allow tradeoff functions in their marginal-constrained entropy accumulation theorem to depend on earlier public outcomes. We give a two-round classical counterexample for every Rényi order $1<\alpha\leq\infty$. The entire scoring rule is fixed in advance, and neither channel uses previous outcomes. A public bit reveals the next signal despite a product signal marginal. The violation persists with a fresh secret bit in each round. We identify the invalid step in Eq.~(121) of the original proof, characterize its validity by a common affine upper bound and derive a corrected accumulation inequality. If each round allows at most two score functions and each takes values in an interval of length at most one, the largest overestimate in $n$ rounds is $(n-1)\Delta_\alpha$ bits for both the original and the normalized scores. Here $\Delta_\alpha=t^{-1}\log_2(2b/(1+b))$, $b=2^t$ and $t=1-1/\alpha$. We also determine the exact maximum when the number of functions and their allowed ranges vary by round. The bounds allow quantum side information and are attained by classical protocols. We identify the affected step in two analyses of quantum key distribution.
\end{abstract}

\section{The adaptive statement}
Equation numbers cited from \cite{AT} refer to the PDF of Arqand and Tan \cite{AT}, \emph{Quantum} \textbf{10}, 2273 (2026). Their Theorem~4.1a concerns public test outcomes. Theorem~4.1b also allows private test data. All spaces are finite dimensional and logarithms are to base two.

Let $\sigma_j$ be a state on $A_{j-1}$ for $1\le j\le n$. Start with an arbitrary extension $\omega$ of the prescribed product marginal by a memory $E_0$. Apply the channels $\mathcal M_j$ successively, leaving earlier outputs and later signals untouched.
\begin{equation}\label{eq:1}
  \omega_{A_0\cdots A_{n-1}}=\sigma_1\otimes\cdots\otimes\sigma_n,\qquad \mathcal M_j\colon A_{j-1} E_{j-1}\to S_j C_j Y_j E_j .
\end{equation}
Here $Y_j$ denotes the public classical register $\widehat C_j$ of \cite{AT}, $C_j$ is a private classical register and $K_j=S_j C_j$. Trivial $C_j$ give the setting of Theorem~4.1a. Write $\rho$ for the final state. A public history $h=y_{<j}$ selects a real score $f_{j,h}(c_j,y_j)$. For $1<\alpha\le\infty$ put
\begin{equation}\label{eq:2}
  \kappa_{j,h}=\inf_{\nu\in\Sigma_j} H_\alpha^{\uparrow,f_{j,h}}(K_j|Y_j E_j R)_\nu,\qquad \hat f_{j,h}=f_{j,h}+\kappa_{j,h}.
\end{equation}
The set $\Sigma_j$ consists of outputs of $\mathcal M_j\otimes\id_R$ on states of $A_{j-1}E_{j-1}R$ with marginal $\sigma_j$ on $A_{j-1}$. The reference $R$ can purify the channel input. Write $F(c^n,y^n)=\sum_j f_{j,y_{<j}}(c_j,y_j)$ and define $\widehat F$ analogously from the normalized scores.

\rhdg{Claim under examination}Equations (104) and (107) of \cite{AT}, or (114) and (117) with private test data, assert
\begin{equation}\label{eq:3}
  H_\alpha^{\uparrow,F}(K^n|Y^n E_n)_\rho\ge\sum_j\min_h\kappa_{j,h},\qquad H_\alpha^{\uparrow,\hat F}(K^n|Y^n E_n)_\rho\ge 0.
\end{equation}
The distinction that matters is whether the selected score varies with $h$. A deterministic table fixed in advance can select different scores on different histories. Section~3 gives an example in which the first outcome selects the higher score with certainty. Section~5 shows precisely when the marginal constraint suffices to rule out an increase in the single-round cost.

\pstart
\begingroup
\setlength{\abovedisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{5pt}
\section{The marginal constraint in Eq.~(121)}
\subsection{Weighted entropy and classical flags}
Let $t=1-1/\alpha$, with $t=1$ at infinity. Write $K=SC$, let $B$ contain the remaining side information, and define $Z_f(\rho)=2^{-t H_\alpha^{\uparrow,f}(K|YB)_\rho}$. For trivial $C$, Eq.~(86) of \cite{AT} gives
\begin{equation}\label{eq:4}
  Z_f(\rho)=\sum_y p(y)2^{t[f(y)-H_\alpha^\uparrow(S|B)_{\rho|y}]}.
\end{equation}
For general $C$, denote by $\rho[f]$ the positive operator obtained by multiplying each subnormalized classical block $(c,y)$ of $\rho$ by $2^{t f(c,y)}$, retaining both labels. For $W\geq 0$ set
\begin{equation}\label{eq:5}
  V(K|B,W)=\inf_{\xi_B>0,\ \mathrm{Tr}\xi_B=1}\|(I_K\otimes\xi_B^{-t/2})W(I_K\otimes\xi_B^{-t/2})\|_\alpha .
\end{equation}
Use the Schatten $\alpha$-norm, with the operator norm at infinity. We claim that
\[
  Z_f(\rho)=V(SC|YB,\rho[f]).
\]
Pinching $Y$ fixes $\rho[f]$, so data processing permits a conditioning density with blocks $q_y\xi_y$, $\Tr\xi_y=1$. At finite order the cost for $y$, before the factor $q_y^{-t}$, is
\[
 v_y=\inf_{\xi_y>0,\,\Tr\xi_y=1}
 \left(\sum_c p(c,y)^\alpha
  2^{(\alpha-1)\left[f(c,y)+D_\alpha(\rho_{SB|c,y}\Vert I_S\otimes\xi_y)\right]}\right)^{1/\alpha}.
\]
Here $D_\alpha$ is the sandwiched divergence and zero-probability terms are omitted. Taking the $\alpha$th power of the direct-sum norm over $c$ gives the sum above since $\alpha t=\alpha-1$. All private letters in a public block share one $\xi_y$. Optimizing the public masses gives
\begin{equation}\label{eq:6}
  \inf_{q}\|(v_y q_y^{-t})_y\|_\alpha=\sum_y v_y .
\end{equation}
Indeed, Hölder's inequality applied to $v_y=(v_y q_y^{-t})q_y^t$ gives the lower bound. Take $q_y\propto v_y$, approaching any zero weights by positive ones. The result agrees with \cite[Definition~4.1, Eq.~(83)]{AT}. In particular, a classical conditioning flag averages the conditional costs.

At infinity the outer norm in \eqref{eq:6} becomes a maximum. To verify the limiting convention in \cite{AT}, write $W_\alpha=\rho[f]$ and $V_\alpha=V(SC|YB,W_\alpha)$. Along a subsequence realizing the lower limit, compactness gives nearly minimizing densities $\xi_\alpha\to\xi_*$. The operator norm bound gives $W_\alpha\le (V_\alpha+o(1))I_{SC}\otimes\xi_\alpha^t$. Passing to the limit gives $V_\infty\le\liminf V_\alpha$ by regularizing $\xi_*$. Testing any fixed faithful density gives $\limsup V_\alpha\le V_\infty$ after minimization.

\subsection{Conditioning on the incoming history}
The augmented channel defined just after \cite[Eq.~(118)]{AT} first applies $\mathcal M_j\otimes\mathcal P_j$. The pinching channel $\mathcal P_j$ dephases the incoming public history in its classical basis and retains it on the conditioning side. Given $h,c,y$, the channel $\mathcal D_j$ then prepares a fresh secret register $D$ of Rényi entropy $M-f_{j,h}(c,y)$, where $M$ exceeds all scores. Suppressing the round index, \cite[Eq.~(121)]{AT} evaluates the augmented entropy infimum $a$ as
\begin{equation}\label{eq:7}
  a=M+\min_h\kappa_h .
\end{equation}
For history probabilities $p_h$ and conditional signal states $\tau_h$, the constraint is only
\begin{equation}\label{eq:8}
  \sum_h p_h\tau_h=\sigma .
\end{equation}
A constant history gives $a\le M+\min_h\kappa_h$. The proof needs the reverse inequality. Yet \eqref{eq:8} fixes only the average. A conditional input with $\tau_h\ne\sigma$ falls outside the optimization in \eqref{eq:2}.
\par\endgroup

\pstart
\section{A two-round classical counterexample}
\begin{proposition}\label{pr:copied}
Both inequalities in \eqref{eq:3} fail for a single pair of classical channels and a scoring rule independent of the Rényi order. The same construction violates both adaptive bounds in Eq.~(147) of \cite[Corollary~4.2]{AT}.
\end{proposition}
\begin{proof}
Let $A_0$ be one dimensional. Let $E_0$ and $A_1$ be classical copies of a uniform bit, with joint state
\begin{equation}\label{eq:9}
  \omega_{E_0 A_1}=\tfrac{1}{2} |00\rangle\langle 00|+\tfrac{1}{2} |11\rangle\langle 11|.
\end{equation}
The signal marginal is the product of the unique state on $A_0$ and $\sigma_2=I/2$ on $A_1$. Equivalently, one can tensor in an independent nontrivial $A_0$ and discard it in round one.

The first channel measures $E_0$ in the computational basis and outputs the public bit $H=Y_1$. The second measures $A_1$ in the same basis and outputs $Y=Y_2$. All secrets and remaining memories are trivial. Before the experiment, fix the entire table
\begin{equation}\label{eq:10}
  f_1=0,\qquad f_{2,h}(y)=\mathbf{1}\{y=h\}.
\end{equation}
Thus on the two letters $y=0,1$ the score vectors are $(1,0)$ for $h=0$ and $(0,1)$ for $h=1$. Both channels are fixed. In particular, the second measurement has no access to $H$.

For every extension of the prescribed second marginal, $Y$ is uniform. Extra side information cannot change \eqref{eq:4} because the secret is trivial. Hence $\kappa_1=0$ and for each fixed $h$,
\begin{equation}\label{eq:11}
  2^{-t\kappa_{2,h}}=(1+2^t)/2,\qquad \kappa_{2,h}=-t^{-1}\log[(1+2^t)/2]>-1.
\end{equation}

In the actual experiment $H=Y$ with probability one. The total score is one, so the raw weighted entropy is $-1$. This contradicts the first inequality in \eqref{eq:3}. The second fails because
\begin{equation}\label{eq:12}
  H_\alpha^{\uparrow,\hat F}(K^2|Y^2 E_2)_\rho=-t^{-1}\log[2^{t+1}/(1+2^t)]<0.
\end{equation}
The expressions hold at $t=1$ as well. At order two the raw entropy is $-1$ bit and the proposed lower bound is approximately $-0.543107$ bits.

For the tensor-product statement \cite[Eq.~(147)]{AT}, take $B_0=E_0$ and let $B_1$, $I_1$, $I_2$ and the global reference $\widehat E$ be trivial. The two measurements act on $A_0B_0$ and $A_1B_1$ separately. The marginal constraint on $A_0A_1$ permits the correlation between $B_0$ and $A_1$ in \eqref{eq:9}. The reference $\widetilde E$ in the single-round infima is still arbitrary. It cannot change \eqref{eq:11}, so both proposed bounds fail by exactly the same amount.
\end{proof}

\subsection{A direct check of Eq.~(121)}
Conditional on $H=h$, the signal is $|h\rangle\langle h|$. This realizes the largest possible score on both histories. No other input can exceed one. Equation~\eqref{eq:4} and the auxiliary-register identity \cite[Lemma~4.2]{AT} therefore give the exact augmented infimum in round two,
\begin{equation}\label{eq:13}
  a=M-1<M-t^{-1}\log[(1+2^t)/2]=M+\min_h\kappa_{2,h}.
\end{equation}
Averaging over the two histories restores the prescribed state $I/2$. Conditioning on either history removes all uncertainty about the second outcome. Both histories occur in the experiment, so restricting to reachable histories leaves the gap intact.

\pstart
\subsection{Fresh secret bits in both rounds}
The same construction gives a violation with positive raw weighted entropy. For each round $j$, choose $r_j\in\{0,1\}$ and append $r_j$ fresh, uniformly random bits to $S_j$. The channels prepare these bits independently of one another and of the input and its purifying reference. Leave $C_j$ trivial and keep the scoring table \eqref{eq:10} unchanged.

Put $r=r_1+r_2$ and let $\pi_{r_j}=2^{-r_j}I_{2^{r_j}}$. Tensoring a secret with $\pi_{r_j}$ multiplies the norm in \eqref{eq:5} by $\|\pi_{r_j}\|_\alpha=2^{-tr_j}$ for every reference density. Hence each local infimum increases by $r_j$ and the raw global entropy increases by $r$. Writing
\[
  \Delta_\alpha=\frac1t\log\frac{2b}{1+b}=1-\frac1t\log\frac{1+b}{2}>0,\qquad b=2^t,
\]
we obtain the following identities for the modified channels.
\[
  H_\alpha^{\uparrow,F}=r-1,\qquad
  \sum_j\min_h\kappa_{j,h}=r-1+\Delta_\alpha,\qquad
  H_\alpha^{\uparrow,\widehat F}=-\Delta_\alpha .
\]
In particular, two independent secret bits give a raw value of one bit while the claimed bound exceeds one at every order. The normalization removes the added entropy exactly. For example, $\Delta_2=1-2\log((1+\sqrt{2})/2)$ and $\Delta_\infty=\log(4/3)$. Table~\ref{tab:examples} displays the order-two values.

\begin{table}[h!]
 \centering\small
 \renewcommand{\arraystretch}{1.15}
 \setlength{\tabcolsep}{6pt}
 \begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
 \toprule
 \textbf{Fresh secret bits} & \textbf{Raw entropy} & \textbf{Claimed lower bound} & \textbf{Normalized entropy}\\
 \midrule
 None & $-1$ & $-0.543107$ & $-0.456893$\\
 Round two only & $0$ & $0.456893$ & $-0.456893$\\
 Both rounds & $1$ & $1.456893$ & $-0.456893$\\
 \bottomrule
 \end{tabular*}
 \caption{Weighted entropies in bits for $\alpha=2$. The claimed lower bound applies to the raw entropy. The normalized bound in \eqref{eq:3} is zero in every row.}
 \label{tab:examples}
\end{table}

\section{Scope of the counterexample}
Proposition~\ref{pr:copied} contradicts the adaptive statements of both Theorems~4.1a and~4.1b in \cite{AT}, since trivial private test registers are allowed in the latter. The tensor-product example concerns the two adaptive inequalities in \cite[Eq.~(147)]{AT}. The channel chain rule \cite[Theorem~3.1]{AT} and the auxiliary-register identity \cite[Lemma~4.2]{AT} remain inputs to our argument.

\subsection{Scores independent of the public record}
Suppose $f_{j,h}=f_j$ for every $h$. The $f_j$ may vary with the round. The incoming history can be absorbed into the unrestricted reference in \eqref{eq:2}, and a constant history realizes the converse inclusion at the level of costs. Thus \eqref{eq:7} holds and the chain rule gives both bounds in \eqref{eq:3}.

The event-conditioned bounds in \cite[Theorems~4.2a and~4.2b]{AT} do not require the adaptive form of Eq.~(121). Fix a common score before deriving \cite[Eq.~(134)]{AT}, as in the specialization leading to (135) for Theorem~4.2a. For Theorem~4.2b one can make the same choice before the relaxation in (139). The optimization over that common score can follow the bound. In the proof of Corollary~4.1 of \cite{AT}, the fixed affine min-tradeoff function $f_{\min}$ determines the entropies of the auxiliary registers prepared by the read-and-prepare channels $\mathcal D_j$. The identity channels in \cite[Eq.~(144)]{AT} carry the earlier public registers forward.

\pstart
\section{When does the original bound hold?}
Fix a round, its channel $\mathcal M\colon AE\to SCY\Eout$ and the family of scores indexed by public histories $h$. Work on the support of the prescribed signal marginal $\sigma$. For a signal state $\tau$ on that support, define
\begin{equation}\label{eq:14}
 G_h(\tau)=\sup_{\omega_{AER}:\,\omega_A=\tau}
 Z_{f_h}\bigl((\mathcal M\otimes\id_R)(\omega)\bigr),
 \qquad G_h(\sigma)=2^{-t\kappa_h}.
\end{equation}
The conditioning systems are $Y\Eout R$. All finite references may be used. To see why a copy of $AE$ suffices, purify the input marginal on $AE$. Every extension can be obtained by a channel on the purifier. Data processing on the conditioning side can only decrease the cost, also after weighting the classical blocks.

The $G_h$ are finite and positive for finite scores. Each is concave. Indeed, mix two nearly optimal extensions for a fixed $h$ and keep the mixture label in the reference. Equation~\eqref{eq:6} gives the corresponding convex combination of their costs. Taking the approximation error to zero proves concavity.

Define the largest average compatible with \eqref{eq:8} by
\begin{equation}\label{eq:15}
 L(\sigma)=\sup\left\{\sum_h p_h G_h(\tau_h)\ \bigg|\ 
       p_h\geq 0,\quad\sum_h p_h\tau_h=\sigma\right\}.
\end{equation}
Each $\tau_h$ is normalized, so the weights sum to one. Zero weights are allowed. Splitting a history into labels with the same score leaves the supremum unchanged, since merging the labels cannot lower the objective by concavity.

\subsection{An exact local criterion}
\begin{theorem}\label{th:local}
The augmented infimum is $a=M-t^{-1}\log L(\sigma)$. Write $m=\max_h G_h(\sigma)$. Equation~\eqref{eq:7} holds if and only if a Hermitian operator $Q$ on the support of $\sigma$ satisfies
\begin{equation}\label{eq:16}
 G_h(\tau)\le\Tr(Q\tau)\quad\text{for all } h,\tau,
 \qquad \Tr(Q\sigma)=m .
\end{equation}
For normalized scores replace $G_h$ by $g_h=G_h/G_h(\sigma)$ and set $m=1$. Then the common affine upper bound touches every normalized function at $\sigma$.
\end{theorem}

\begin{proof}
Pinch the incoming history and condition on $h$. By \cite[Lemma~4.2]{AT} and \eqref{eq:6}, the augmented cost is the average of the conditional costs times $2^{-tM}$. Each conditional cost is at most $G_h(\tau_h)$. This bounds the augmented cost by $2^{-tM}L(\sigma)$ even for an initially coherent history register.

Conversely, for any decomposition in \eqref{eq:15} choose nearly optimal extensions separately and place them in diagonal history blocks of weights $p_h$. Their signal marginal is exactly $\sigma$. The supremum of augmented costs is therefore $2^{-tM}L(\sigma)$. Applying the decreasing function $z\mapsto-t^{-1}\log z$ gives the formula for $a$.

A constant history gives $L(\sigma)\ge m$, while averaging \eqref{eq:16} gives $L(\sigma)\le m$. For necessity, define $L(\tau)$ by replacing $\sigma$ on the right in \eqref{eq:15} by $\tau$. Mixing decompositions and merging equal histories proves concavity. This finite function dominates each $G_h$. The state $\sigma$ lies in the relative interior of the state space on its support. Apply the subgradient theorem to $-L$ \cite[Theorem~23.4]{RA} and absorb the affine constant into a multiple of the identity. The resulting affine majorant is $\Tr(Q\tau)$ with $\Tr(Q\sigma)=L(\sigma)$, equal to $m$ under \eqref{eq:7}. Finally, adding $\kappa_h$ to a score multiplies its cost by $2^{t\kappa_h}=1/G_h(\sigma)$.
\end{proof}

\pstart
\subsection{From the local criterion to a protocol bound}
For each round write $L_j$ for \eqref{eq:15} evaluated at its prescribed marginal. By \cite[Theorem~3.1, Eq.~(119)]{AT} the augmented entropy is at least the sum of the augmented infima. In each block $(c^n,y^n)$ the auxiliary state factors from the other systems and has norm $\|\bigotimes_j\delta_{D_j}\|_\alpha=2^{-t(nM-F(c^n,y^n))}$. Thus \eqref{eq:5} gives the augmented cost $2^{-tnM}Z_F(\rho)$, as in \cite[Eq.~(120)]{AT}. By Theorem~\ref{th:local}, cancelling $nM$ yields
\begin{equation}\label{eq:17}
 H_\alpha^{\uparrow,F}(K^n|Y^n E_n)_\rho
 \geq -t^{-1}\sum_{j=1}^n\log L_j .
\end{equation}
The same construction applies to $\widehat F$ using the normalized functions. A common upper bound as in \eqref{eq:16} at each round recovers the corresponding inequality in \eqref{eq:3}. A normalized certificate $Q$ also gives a raw certificate $mQ$, since $G_h(\sigma)\le m$. The operator may change from round to round. Separate operators $Q_h$ within a round would give $\sum_h p_h\Tr(Q_h\tau_h)$, which the marginal constraint alone does not determine.

\begin{proposition}[Tightness of the corrected accumulation bound]\label{pr:tight}
For every $1<\alpha\leq\infty$, the two-round construction of Section~3 attains equality in \eqref{eq:17} and in its normalized counterpart. This holds for every choice of $r_1,r_2\in\{0,1\}$ in Section~3.2, including $r_1=r_2=0$.
\end{proposition}

\begin{proof}
Write $L_{g,j}$ for \eqref{eq:15} with the normalized functions $g_{j,h}=G_{j,h}/G_{j,h}(\sigma_j)$. In the first round the score is zero and the $r_1$ secret bits are uniform and independent of all side information. By \eqref{eq:4} the first-round cost is constant, so
\[
  L_1=2^{-tr_1},\qquad L_{g,1}=1.
\]
For the second round fix $h$ and let $\tau$ be any signal state. The probability of $Y=h$ is $u_h=\langle h|\tau|h\rangle$. Conditional on either outcome of positive probability, the secret has entropy $r_2$ even given the reference. Thus every extension of $\tau$ gives the same cost in \eqref{eq:14}. Equations \eqref{eq:4} and \eqref{eq:10} give
\[
 G_{2,h}(\tau)
 =2^{-tr_2}\bigl[(1-u_h)+2^tu_h\bigr]
 \leq 2^{t(1-r_2)} .
\]
At $\sigma_2=I/2$ the cost is $2^{-tr_2}c_t$ for both histories, where $c_t=(1+2^t)/2$. Dividing by this value gives $g_{2,h}(\tau)\leq 2^t/c_t$.

Both upper bounds hold term by term in every admissible average in \eqref{eq:15}. Measuring $E_0$ in \eqref{eq:9} decomposes the state of $A_1$ as
\[
 p_0=p_1=\tfrac12,\qquad
 \tau_h=|h\rangle\langle h|,\qquad
 \sum_{h=0}^1 p_h\tau_h=I/2 .
\]
Here $u_h=1$ on each branch. This single decomposition attains both upper bounds, so $L_2=2^{t(1-r_2)}$ and $L_{g,2}=2^t/c_t$. Consequently, for $r=r_1+r_2$,
\[
 \begin{aligned}
 -t^{-1}\log(L_1L_2)&=r-1,\\
 -t^{-1}\log(L_{g,1}L_{g,2})&=-1+t^{-1}\log c_t=-\Delta_\alpha .
 \end{aligned}
\]
In the actual protocol $Y=H$ almost surely, so $F=1$. For either history \eqref{eq:2} gives $\widehat F=F+\kappa_1+\kappa_{2,h}=1+r-t^{-1}\log c_t$. The $r$ secret bits are uniform and independent of the transcript. Hence, also at $t=1$,
\[
 H_\alpha^{\uparrow,F}=r-F=r-1,\qquad
 H_\alpha^{\uparrow,\widehat F}=r-\widehat F=-1+t^{-1}\log c_t=-\Delta_\alpha .
 \qedhere
\]
\end{proof}

\pstart
\subsection{Why the quantifier matters}
\rhdg{Uniformity over prefixes}Write $L_g$ for \eqref{eq:15} formed with $g_h$. Suppose $L_g(\sigma)>1$. Choose a decomposition with average strictly above one and extensions $\omega^h_{AER}$ close enough to their suprema that the strict inequality persists. A common finite reference $R$ suffices. Store the label in a classical register $H$ and prepare
\[
  \Omega_{HAER}=\sum_h p_h |h\rangle\langle h|_H\otimes\omega^h_{AER},
  \qquad \Omega_A=\sigma .
\]
In the sequential model take a trivial first signal and initial memory $HER$. The first channel announces $H$, passes $E_1=ER$ forward, has trivial secret and scores zero. In the last round use
\[
  \widetilde{\mathcal M}_2=\mathcal M\otimes\id_R
    \colon AER\longrightarrow SCY\Eout R ,
    \qquad E_2=\Eout R .
\]
Here the class of protocols must permit an identity channel on $R$ alongside the last map. This leaves \eqref{eq:14} unchanged. The forwarded $R$ can be absorbed into the optimizing reference, and conversely one can append an independent pure $R$. By \eqref{eq:6} the resulting normalized cost exceeds one. A history tuple may be announced as one letter. The same argument with $L(\sigma)>m$ violates the raw bound.

In the tensor-product model of \cite[Corollary~4.2]{AT} the last channel can be kept unchanged. Take $A_0$ trivial, $B_0=H$, $A_1=A$, $B_1=E$, $\widehat E=R$ and $I_2=\Eout$, with $I_1$ trivial. The first map reads $H$ and the second applies $\mathcal M$ to $AE$. The external reference stays available throughout.

\rhdg{A fixed prefix}Necessity above concerns a guarantee uniform over these extensions and prefixes. Replace the first channel of Section~3 by one that discards its input and announces an independent fair coin. Write $x$ for the probability of zero on the second signal. From \eqref{eq:10},
\begin{equation}\label{eq:18}
 g_0(x)=1+s(2x-1),\qquad g_1(x)=1-s(2x-1),\qquad
 s=\frac{2^t-1}{2^t+1}.
\end{equation}
Their opposite slopes exclude a common affine upper bound touching at $x=1/2$. Yet the coin leaves $x=1/2$ on both histories for every admissible initial extension. The actual normalized cost is therefore
\[
  \tfrac12 g_0(1/2)+\tfrac12 g_1(1/2)=1
  \quad<\quad 1+s=L_{g,2}.
\]
Since $L_{g,1}=1$, the normalized version of \eqref{eq:17} gives $-t^{-1}\log(1+s)=-\Delta_\alpha$ for this protocol. The actual normalized entropy is zero, strictly above this bound. Only the original first round realizes the maximizing decomposition.

\subsection{The largest discrepancy with two score functions per round}\label{sec:gap}
Let $H^F$ and $H^{\widehat F}$ denote the two weighted entropies in \eqref{eq:3}. We measure the excess of each proposed lower bound over the corresponding entropy, in bits. With $\kappa_*=\sum_j\min_h\kappa_{j,h}$, define the signed gaps
\begin{equation}\label{eq:19}
 \Gamma_{\rm raw}=\kappa_*-H^F,\qquad
 \Gamma_{\rm norm}=-H^{\widehat F}.
\end{equation}
For any scores $u\leq v$ pointwise, $\rho[u]\leq\rho[v]$ in positive semidefinite order. Congruence by the same operator in \eqref{eq:5} preserves this order. The ordered eigenvalues and hence the Schatten norms are monotone, including the operator norm. Taking the infimum gives $Z_u\leq Z_v$. Also, $Z_{u+c}=2^{tc}Z_u$ for a constant $c$. Since $\widehat F\geq F+\kappa_*$ pointwise, $H^{\widehat F}\leq H^F-\kappa_*$ and therefore $\Gamma_{\rm raw}\leq\Gamma_{\rm norm}$.

\pstart
\begin{theorem}[Sharp discrepancy for two score functions]\label{th:sharp}
Fix $n\geq 1$ and $1<\alpha\leq\infty$ in the model of \eqref{eq:1}--\eqref{eq:3}. For each round $j$, let $d_j$ be the number of distinct functions of $(c,y)$ among
\[
  u_{j,h}=f_{j,h}-\min_{c,y} f_{j,h}(c,y)
\]
as $h$ ranges over all public histories. Assume $d_j\leq 2$ and $\max_{c,y}u_{j,h}(c,y)\leq1$ for all $j,h$. Let $N_2$ count the rounds with $d_j=2$. Then
\begin{equation}\label{eq:20}
 \Gamma_{\rm raw}\leq\Gamma_{\rm norm}\leq N_2\Delta_\alpha
 \leq(n-1)\Delta_\alpha,\qquad
 \Delta_\alpha=\frac1t\log\frac{2b}{1+b},\quad b=2^t .
\end{equation}
For any prescribed set of $N_2$ such rounds in $\{2,\ldots,n\}$, a single classical construction attains $N_2\Delta_\alpha$ for both gaps and all orders. In particular, over all admissible states, channels and scores in this class,
\begin{equation}\label{eq:21}
 \max\Gamma_{\rm raw}=\max\Gamma_{\rm norm}=(n-1)\Delta_\alpha .
\end{equation}
\end{theorem}

Here $\Delta_\alpha$ is the constant in Section~3.2. The count $d_j$ concerns functions up to additive constants. The example uses at most two functions even before shifting.

\begin{proof}
\textit{Upper bound.}
The comparison following \eqref{eq:19} and the normalized form of \eqref{eq:17} give
\[
  \Gamma_{\rm raw}\leq \Gamma_{\rm norm}
  \leq t^{-1}\sum_{j=1}^n\log L_{g,j}.
\]
Fix a round and omit $j$. Write $u_1,\ldots,u_d$ for its distinct shifted functions, and $T_i$ for the cost \eqref{eq:14} with score $u_i$. For a history of type $i$, the constant shift cancels in $g_h(\tau)=T_i(\tau)/T_i(\sigma)$. We use this cancellation only for the normalized costs.

Since $0\leq u_i,u_\ell\leq1$, we have $u_i\geq u_\ell-1$ pointwise. Thus $Z_{u_i}\geq b^{-1}Z_{u_\ell}$ on every output state, including those with a private test register and quantum side information. Taking suprema over the same extensions in \eqref{eq:14} gives
\begin{equation}\label{eq:22}
  T_i(\tau)\geq b^{-1}T_\ell(\tau)
  \qquad\text{for all }i,\ell,\tau .
\end{equation}
This comparison does not require the two suprema to have a common optimizer.

For any decomposition in \eqref{eq:15}, let $\mathcal H_i$ be the histories of type $i$ and set
\[
 z_i=\sum_{h\in\mathcal H_i}p_hT_i(\tau_h),\qquad
 z=\sum_i z_i>0,\qquad q_i=z_i/z .
\]
For each $i$, concavity of $T_i$ and the comparison \eqref{eq:22} for all other types give
\[
 T_i(\sigma)\geq\sum_h p_hT_i(\tau_h)
 \geq z_i+b^{-1}\sum_{\ell\ne i}z_\ell
 =z_i+(z-z_i)/b .
\]
Substituting these lower bounds for the denominators yields
\begin{equation}\label{eq:23}
 \sum_h p_hg_h(\tau_h)
 =\sum_i\frac{z_i}{T_i(\sigma)}
 \leq\sum_i\frac{bq_i}{1+(b-1)q_i}
 \leq\frac{db}{d+b-1}.
\end{equation}
Indeed, $\phi(q)=bq/(1+(b-1)q)$ is concave on $[0,1]$ since
\[
 \phi''(q)=-\frac{2b(b-1)}{(1+(b-1)q)^3}\leq0 .
\]
As $\sum_iq_i=1$, Jensen's inequality gives $\sum_i\phi(q_i)\leq d\phi(1/d)$, including when some types have zero weight. Taking the supremum in \eqref{eq:23} gives $L_g\leq1$ for $d=1$ and $L_g\leq 2b/(1+b)$ for $d=2$. These bounds contribute at most zero and $\Delta_\alpha$ bits, respectively. The first round has only the empty history, so $N_2\le n-1$. This proves \eqref{eq:20}.

\pstart
\noindent\textit{Attainment by classical channels.}
Fix $J\subseteq\{2,\ldots,n\}$ with $|J|=N_2$. Let $X_1,\ldots,X_n$ be independent fair bits. Put $X_j$ in $A_{j-1}$ and classical copies of $X_2,\ldots,X_n$ in $E_0$. Thus the signal marginal is $(I/2)^{\otimes n}$, as required by \eqref{eq:1}. The sequential construction uses $n-1$ bits of initial memory.

In round $j$, measure $A_{j-1}$ in the computational basis to obtain $U_j$. For $j<n$, read the first remaining memory bit as $V_j$ and forward the rest. Set $V_n=0$. Announce $Y_j=(U_j,V_j)$ and prepare a fresh uniform secret bit $S_j$ independent of the input, its reference and all other secret bits. Take $C_j$ trivial. The channels have no access to earlier announcements. On every history, including those of probability zero, use the fixed rule
\begin{equation}\label{eq:24}
 f_{j,h}(u,v)=
 \begin{cases}
  \mathbf 1\{u=v_{j-1}\}, & j\in J,\\
  0, & j\notin J ,
 \end{cases}
 \qquad h=((u_1,v_1),\ldots,(u_{j-1},v_{j-1})).
\end{equation}

In the local optimization for $j\in J$, the label $v_{j-1}$ in the score is fixed, while $U_j$ is uniform for every extension of $\sigma_j=I/2$. The match probability is $1/2$. The secret $S_j$ is uniform even given $(U_j,V_j)$, the remaining memory and the reference. Thus \eqref{eq:4} gives $G_{j,h}(\sigma_j)=2^{-t}(1+2^t)/2$ and $\kappa_{j,h}=\Delta_\alpha$. For $j\notin J$ the corresponding values are $2^{-t}$ and $1$. Hence $\kappa_*=n-N_2+N_2\Delta_\alpha$.

In the actual protocol $U_j=V_{j-1}=X_j$ for $j\in J$. Every such round scores one. As the shifts are independent of $h$, the scores on the support are $F=N_2$ and $\widehat F=N_2+\kappa_*=n+N_2\Delta_\alpha$. All $n$ secret bits remain uniform and independent of the transcript and final memory. Consequently
\begin{equation}\label{eq:25}
 H^F=n-N_2,\qquad H^{\widehat F}=-N_2\Delta_\alpha,\qquad
 \Gamma_{\rm raw}=\Gamma_{\rm norm}=N_2\Delta_\alpha .
\end{equation}
For $J=\{2,\ldots,n\}$, the raw entropy is one bit and the claimed lower bound is $1+(n-1)\Delta_\alpha$ bits. This proves \eqref{eq:21} for all $n\geq1$. The proof applies directly at $t=1$.
\end{proof}

\rhdg{Equality in the corrected bounds}In each round in $J$ the actual history fixes the signal to $|v_{j-1}\rangle$. These conditional states average to $I/2$ and maximize the score on every branch. By \eqref{eq:4} their cost is $1$, the maximum possible with one independent secret bit and score at most one. Thus $(L_j,L_{g,j})=(1,2^{t+1}/(1+2^t))$ on $J$ and $(2^{-t},1)$ elsewhere. Equation~\eqref{eq:17} and its normalized counterpart both give equality in \eqref{eq:25}.

\rhdg{Tensor-product channels}The same maximum holds in the model of \cite[Corollary~4.2]{AT}. For the upper bound, let $E_{j-1}$ consist of $B_{j-1}\cdots B_{n-1}$, $I_{<j}$ and $\widehat E$. Apply the local channel to $A_{j-1}B_{j-1}$ and forward the remaining systems unchanged. In \eqref{eq:14} these systems can be absorbed into the reference, or supplied in a fixed pure state for the converse inclusion. The local costs agree and $E_n=I^n\widehat E$. For equality, place a copy of $X_{j+1}$ in $B_{j-1}$ for $j<n$. Take $B_{n-1}$, $I^n$ and $\widehat E$ trivial. The same local measurements and fresh secret bits reproduce \eqref{eq:24}--\eqref{eq:25}.

\rhdg{Size of the discrepancy}Let $\psi(t)=\log((1+2^t)/2)$. Since $\psi(0)=0$, $\psi'(0)=1/2$ and $\psi''(t)=(\ln 2)2^t/(1+2^t)^2>0$, the ratio $\psi(t)/t$ increases strictly from its limit $1/2$ at zero. Hence
\begin{equation}\label{eq:26}
 \log(4/3)\leq\Delta_\alpha=1-\psi(t)/t<1/2 .
\end{equation}
No uniform $o(n)$ subtraction can repair either bound in \eqref{eq:3}, even if $\alpha$ tends to one from above. Intermediate losses are possible. For even $n$, activating only the even rounds gives $n\Delta_\alpha/2$, while $N_2=\lfloor\sqrt n\rfloor$ for $n\geq2$ gives a gap of order $\sqrt n$.

\pstart
\subsection{Varying the number and range of score functions}\label{sec:general}
The number of score functions and their ranges can vary independently across rounds. Equation~\eqref{eq:23} controls the contribution of each round separately.

\begin{corollary}[Exact discrepancy for varying score families]\label{cor:general}
Fix $1<\alpha\leq\infty$. In \eqref{eq:1}--\eqref{eq:3}, take integers $k_j\geq1$ and finite $w_j\geq0$. Set $k_1=1$ since the first round has only the empty history. With $d_j$ as in Theorem~\ref{th:sharp}, assume $d_j\leq k_j$ and
$\max_{c,y} f_{j,h}(c,y)-\min_{c,y} f_{j,h}(c,y)\leq w_j$ for every $j,h$. Put
\begin{equation}\label{eq:27}
 \delta_\alpha(k,w)=\frac1t\log\frac{kb}{k+b-1},\qquad b=2^{tw}.
\end{equation}
Over all admissible states, channels and scores in arbitrary finite dimensions,
\begin{equation}\label{eq:28}
 \max\Gamma_{\rm raw}=\max\Gamma_{\rm norm}
 =\sum_{j=1}^n\delta_\alpha(k_j,w_j).
\end{equation}
One classical construction attains both maxima for all orders simultaneously.
\end{corollary}

\begin{proof}
In round $j$, the shifted scores lie in $[0,w_j]$, so $u_i\geq u_\ell-w_j$. Thus \eqref{eq:22} holds with $b_j=2^{tw_j}$. Applying \eqref{eq:23} to the $d_j$ functions gives
\[
 L_{g,j}\leq\frac{d_j b_j}{d_j+b_j-1}
 \leq\frac{k_j b_j}{k_j+b_j-1},
\]
where the second inequality uses $b_j\geq1$. The normalized form of \eqref{eq:17} and $\Gamma_{\rm raw}\leq\Gamma_{\rm norm}$ give the upper bounds in \eqref{eq:28}.

For equality, take independent $X_j$ uniform on $\{1,\ldots,k_j\}$. Store $X_j$ in $A_{j-1}$ and copies of $X_2,\ldots,X_n$ in $E_0$. Each round announces $Y_j=(U_j,V_j)=(X_j,X_{j+1})$ using the current signal and the next copy, then forwards the remaining copies. Set $X_{n+1}=V_0=1$. Take $C_j$ trivial, prepare a fresh independent uniform secret bit per round and use
\[
 f_{j,h}(u,v)=w_j\mathbf{1}\{u=v_{j-1}\}.
\]
There are at most $k_j$ choices of $v_{j-1}$. The local optimization holds this label fixed. Every admissible extension makes $U_j$ uniform, so the match probability is $1/k_j$. By \eqref{eq:4},
\[
 \kappa_{j,h}=1-\frac1t\log\frac{k_j+b_j-1}{k_j}
 =1-w_j+\delta_\alpha(k_j,w_j).
\]
In the protocol every match occurs, so $F=\sum_j w_j$ and $\widehat F=F+\kappa_*$ almost surely. The independent secret bits give $H^F=n-F$ and $H^{\widehat F}=n-\widehat F$. Both gaps equal $\kappa_*+F-n=\sum_j\delta_\alpha(k_j,w_j)$.
\end{proof}

\rhdg{Monotonicity and limits}Equation~\eqref{eq:27} gives $\delta_\alpha(2,1)=\Delta_\alpha$ and $\delta_\alpha(k,w)=0$ if $k=1$ or $w=0$. For $k>1$ and $w>0$, we have $1<kb/(k+b-1)<\min\{k,b\}$, so
\begin{equation}\label{eq:29}
 0<\delta_\alpha(k,w)<\min\{w,t^{-1}\log k\}.
\end{equation}
Extending \eqref{eq:27} to real $k>1$ gives
\[
  \frac{\partial\delta_\alpha}{\partial w}=\frac{k-1}{k+b-1},\qquad
  \frac{\partial\delta_\alpha}{\partial k}=\frac{b-1}{t(\ln 2)\,k(k+b-1)} .
\]
Both derivatives are positive in this regime. At fixed $\alpha$, the contribution increases strictly to $w$ as $k\to\infty$ with $w$ fixed, and to $t^{-1}\log k$ as $w\to\infty$ with $k$ fixed.

\pstart
\section{Implications for QKD security proofs}
Theorem~\ref{th:sharp} shows that the discrepancy can affect the leading entropy rate. In variable-length quantum key distribution (QKD), public data can determine the key length even when the score is fixed. The issue here arises when earlier data also select the score.

\rhdg{Choosing adaptive scores}For a fixed score range of width $w$, the worst-case contribution of a round approaches $w$ bits as the number of distinct score functions grows. Limiting their number or narrowing their ranges reduces the bound in Corollary~\ref{cor:general}. Verifying \eqref{eq:16} for the normalized functions in every round certifies that adaptation incurs no loss in \eqref{eq:3}.

\subsection{The use of MEAT in decoy-state BB84}
Tupkary et al.\ \cite[Theorem~6.1]{BB} reproduce the marginal-constrained entropy accumulation theorem (MEAT) of \cite[Theorem~4.1a]{AT}. Three steps in their security proof play different roles.

\rhdg{Theorem 8.1 of \cite{BB}}For $1<\alpha<2$, Eq.~(96) assumes that the weighted entropy for the chosen $\widehat f_{\rm full}$ is nonnegative. Together with the other hypotheses, it yields a variable-length secrecy statement. The counterexample leaves this conditional implication intact.

\rhdg{Theorem 8.2 of \cite{BB}}For a given attack, Eqs.~(112)--(114) define the local optimizations and the normalized global score. The proof invokes Theorem~6.1 to establish nonnegativity in Eq.~(115). For a score selected by earlier announcements, this is the step that requires additional justification.

\rhdg{Theorem 8.3 of \cite{BB}}The proof uses Theorem~8.2 to obtain the entropy premise before bounding the score uniformly over attacks. Its adaptive case depends on that step. Remark~8.8 explicitly permits a rule chosen in advance to use preceding announcements. The table in \eqref{eq:10} illustrates why advance specification alone is insufficient.

\subsection{Source and detector correlations}
Tupkary and Arqand \cite[Theorem~2.1]{DA} likewise fix a marginal in Eq.~(8) and allow scores indexed by earlier public data in Eqs.~(9)--(10). The nonnegativity assertion following Eq.~(10) plays the role of \cite[Theorem~8.2]{BB}. We identify it by formula because the heading of \cite[Theorem~2.1]{DA} cites \cite[Theorem~8.1]{BB}.

For each use one can check the common upper bound \eqref{eq:16} for the normalized functions, fix scores independently of the public record, or prove a bound using restrictions on the histories the protocol can generate. Limits on public alphabets or memory can rule out the worst case. Specific implementations and numerical key rates require separate analysis.

\pstart
\pdfbookmark[1]{Formal verification}{verification}
\section*{Formal verification}
The \texttt{AdaptiveMEAT} project formalizes the protocol model, main results
and supporting arguments across Sections~1--5 in Lean~4.19.0 with
Mathlib~v4.19.0. Table~\ref{tab:formal} uses names relative to the
\texttt{AdaptiveMEAT} namespace. For the main theorem statements,
see \texttt{CheckResults.lean}.

\begin{table}[!ht]
\centering\small
\renewcommand{\arraystretch}{1.05}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Reference} & \textbf{Definition or result} & \textbf{Lean declaration} \\
\midrule
Section~\hyperlink{section.1}{1} & Sequential protocol construction & \decl{Adaptive.Built} \\
Section~\hyperlink{subsection.2.1}{2.1} & Weighted entropy with private data & \decl{PrivateLetters.Z_cost} \\
 & Averaging over classical flags & \decl{Pinching.weighted_flag} \\
Proposition~\ref{pr:copied} & Two-round counterexample & \decl{Protocol.proposition31} \\
Equation~\eqref{eq:13} & Augmented channel entropy & \decl{Eq13.failure121} \\
Section~\hyperlink{subsection.4.1}{4.1} & History-independent scores & \decl{Adaptive.fixed_scores} \\
Theorem~\ref{th:local} & Local recovery criterion & \decl{Adaptive.theorem51} \\
Equation~\eqref{eq:17} & Both accumulation bounds & \decl{Adaptive.accumulation} \\
Proposition~\ref{pr:tight} & Equality in both bounds & \decl{Fresh.proposition52} \\
Theorem~\ref{th:sharp} & Bound for two score functions & \decl{Adaptive.theorem53} \\
 & Attainment on prescribed rounds & \decl{Adaptive.prescribed_active} \\
Equation~\eqref{eq:21} & Exact maximum for two functions & \decl{Adaptive.eq21_uniform} \\
Corollary~\ref{cor:general} & Both maxima in \eqref{eq:28} & \decl{Adaptive.eq28_coordinates} \\
 & Attainment for all orders at once & \decl{Adaptive.eq28_all} \\
\bottomrule
\end{tabular*}
\caption{Selected Lean declarations for Sections~1--5.}
\label{tab:formal}
\end{table}

\noindent
\decl{Paper.theorem31} and \decl{Paper.eq119} formalize the channel chain rule
and its iterated form \cite[Theorem~3.1 and Eq.~(119)]{AT}.
\decl{Adaptive.chain119} derives the protocol inequality used in~\eqref{eq:17}.
For~\eqref{eq:28}, Lean verifies that one protocol attains both maxima
simultaneously for all $1<\alpha\leq\infty$.

\rhdg{Verification record}The log \texttt{verification.txt} confirms that Lean compiled
all 140 local modules and \texttt{AdaptiveMEAT.lean}.
The axiom audit covered 2,073 theorem declarations, including private and
automatically generated ones. It found only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The Lean source and
build log are in a private repository.

\rhdg{Scope}Lean checks each proof against its formal statement.
Whether the formal definitions, hypotheses and conclusions match the paper
requires separate review.
The analysis of the QKD literature in Section~6 lies outside the formalization.

\medskip\noindent{\small\textbf{Use of AI.} ChatGPT 6.3 Astra first flagged the possible gap. The author used Astra and Claude Opus 5.5 for most of the mathematical work, including the counterexample, recovery criterion and sharp bounds, and asked each model to review the other's arguments over several rounds. AI also assisted with the literature review, the Lean formalization, drafting and typesetting. The author has not yet verified every argument independently. This manuscript has not undergone peer review.\par}

\pdfbookmark[1]{References}{references}


\begin{thebibliography}{9}
\small\raggedright
\setlength{\itemsep}{3pt}\setlength{\parsep}{0pt}

\bibitem{AT}
A. Arqand and E. Y.-Z. Tan. Marginal-constrained entropy accumulation theorem. \emph{Quantum} \textbf{10}, 2273 (2026). \href{https://doi.org/10.22331/q-2026-11-18-2273}{doi:10.22331/q-2026-11-18-2273}. \href{https://arxiv.org/abs/2502.02563v5}{arXiv:2502.02563v5}.

\bibitem{RA}
R. T. Rockafellar. \emph{Convex Analysis}. Princeton University Press, Princeton, 1970. Section 23, Theorem 23.4.

\bibitem{BB}
D. Tupkary, S. Nahar, A. Arqand, E. Y.-Z. Tan and N. Lütkenhaus. A rigorous and complete security proof of decoy-state BB84 quantum key distribution. \mbox{\href{https://arxiv.org/abs/2601.18035v1}{arXiv:2601.18035v1} (2026).}

\bibitem{DA}
D. Tupkary and A. Arqand. MEAT with source and detector correlations. \mbox{\href{https://arxiv.org/abs/2611.10817v1}{arXiv:2611.10817v1} (2026).}
\end{thebibliography}
\end{document}